\documentclass[11pt,a4paper,onecolumn]{amsart}
\usepackage[margin=1.02in,includeheadfoot,headheight=14pt]{geometry}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0}}

\setlist[itemize]{leftmargin=2em}
\setlist[enumerate]{leftmargin=2.2em}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Rzero}{R_0}
\newcommand{\kGM}{\mathbf k_{\mathrm{GM}}}
\newcommand{\cB}{\mathcal B}

\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathscr W}
\newcommand{\CoeffGraph}{\mathbf{CoeffGraph}}
\newcommand{\SPol}{\mathbf{SPol}_{R_0}}
\newcommand{\eps}{\epsilon}
\newcommand{\epszero}{\epsilon_0}
\newcommand{\vX}{\mathsf v_X}
\newcommand{\RHT}{\mathrm{RHT}}

\newcommand{\Bk}{\operatorname{Bk}}

\newcommand{\rad}{\operatorname{rad}}

\hypersetup{
  pdftitle={Algebraic Comparison of Torus Boundary States and an Obstruction to Completion},
  pdfauthor={Haoyu Sun},
  pdfsubject={Algebraic comparison and coefficient-topological obstruction},
  pdfkeywords={quantum topology, torus boundary states, cyclotomic interpolation}
}

\title[{\protect\parbox{0.9\textwidth}{\protect\centering
Algebraic Comparison of Torus Boundary States\\
and an Obstruction to Completion}}]
{Algebraic Comparison of Torus Boundary States\\
and an Obstruction to Completion}
\author{Hao-Yu Sun}
\address{Weinberg Institute, The University of Texas at Austin, 2515 Speedway, C1600, Austin, Texas 78712, USA}
\address{SpaceX, USA}
\email{hkdavidsun@utexas.edu}
\hypersetup{pdfkeywords={torus boundary state, cyclotomic interpolation, Hopf pairing, completion obstruction}}

\begin{document}
\begin{abstract}
Torus boundary states admit both root-of-unity coordinates and formal-series
descriptions, but identifying finite states need not identify their completions.  We construct an injective algebraic comparison between compatible Newton interpolation and Hopf-pairing data and the coefficient models of Gukov--Manolescu and Guicardi--Jagadale.  The common domain is \(\mathbb Z[A,A^{-1}][v]\), with three copies indexed by the nonzero mod-two residues of half-integral exponent lattices.  A chosen filling functional takes value one on its normalized reference state and zero on an independent state.  The domain exhausts the finite states generated from the reference state by the specified spectral coordinate over the common coefficient ring.  We then impose uniform
formal convergence together with discrete root coordinates on the first model and specified uniform Laurent-series topologies on the other two.  A cyclotomic interpolation sequence converges to zero in the first model and to the reference state in the other two.  Every coordinate projection of the resulting closed relation is therefore noninjective.  The obstruction persists in extensions retaining these topologies and the scalar multiples of the reference state. The same sequence produces a zero-framed trefoil limit, whose relation to a negative-definite plumbing retains an explicitly computed framing scalar in the target coefficient field.
\end{abstract}
\maketitle
\section{Polynomial agreement and incompatible limits}
\label{sec:introduction}

Write quantum-torus monomials in the order \(Y^nX^m\), with
\(X^mY^n=q^{-2mn}Y^nX^m\), where \(q\) is a formal parameter.
The exponents \(m\) and \(n\) are called the electric and magnetic
coordinates, respectively.  Consider the torus state
\[
 \Omega_0=\sum_{n\in\Z}Y^n(X^{1/2}-X^{-1/2}).
\]
Its magnetic coordinate ranges through all integers, while its electric
support consists of two half-integers.  Multiplying on the right by a
polynomial in
\[
 \vX=\frac{2-X-X^{-1}}{1-q}
\]
still gives a well-defined coefficient state.  The same polynomial has a
cyclotomic description: at an odd prime, the spectral variable takes the
values \((2-q^{i+1}-q^{-i-1})/(1-q)\) in a finite quotient.  This common
polynomial calculus is a natural place to compare boundary states before
asking whether their infinite expansions have the same meaning.

Homological blocks arose from the fivebrane construction of
Gukov--Putrov--Vafa \cite[Section~6.2]{GPV2016} and the reconstruction of
Witten--Reshetikhin--Turaev (WRT) invariants proposed by
Gukov--Pei--Putrov--Vafa
\cite[Conjecture~2.1]{GPPV2017}.  Extending such series to manifolds with
boundary raises a separate question: which operations on finite states
remain continuous after a completion is chosen?

The relevant coefficient models come from the two-variable knot series of
Gukov--Manolescu (GM) \cite[Sections 6--7]{GukovManolescuKnotSeries2020}
and the ordered quantum-torus states of Guicardi--Jagadale (GJ)
\cite[Sections 2--4]{GuicardiJagadaleTQFT2025}.  The cyclotomic model uses a
strict completion in which one finite approximation must satisfy both a
formal congruence at \(A=-1\) and finitely many exact root conditions,
following the companion paper on integral root fibers and closed
factorizations \cite[Sections 6--7]{IntegralRootFibresClosedFactorizations2026}.
Appendix~\ref{app:newton} gives the genus-one quotient, Newton-pullback,
Hopf and cap arguments; it retains the saturated-lattice comparison of
\cite[Theorem 4.7 and equation (2)]{IntegralRootFibresClosedFactorizations2026}.
We use the local name \emph{Newton--Hopf model} for the construction
that records a state's Newton interpolation coordinates, monomial
coordinates, and Hopf-pairing image as a compatible triple.  A finite state
can be identified in these models without identifying their completions.
The distinguished state corresponding to the constant polynomial \(1\)
is called the \emph{primitive}; the root-side cap, or filling functional,
is normalized to take value one on it.

All numbered GJ formula references below use the PDF equation numbers in
\cite{GuicardiJagadaleTQFT2025}, version~1.  Version~2 is also available
\cite{GuicardiJagadaleTQFT2026}; its Sections~3.2--4.1 retain the displayed
pairing and two-twist formulas discussed in Appendix~\ref{app:support}.
We therefore retain the explicit pairing and phase conventions used here,
as well as the original proof locators.  Neither edition supplies the
simultaneous root and uniform coefficient topologies imposed in our
completed comparison problem.

Related comparisons between knot series and cyclotomic expansions use
different completions. Park's inverted Habiro series
\cite[Section~2]{ParkInverted2021} uses reciprocal cyclotomic factors
that expand in powers of the spectral variable or its inverse;
Svoboda's theta-function expression requires a lower bound on its
coefficients \cite[Theorem~1.2]{SvobodaInverted2025}. Park also constructs
skein-to-series maps for nice knot complements and compatible convergent
surgery transforms \cite[Theorems~B--C]{ParkSkeins2026}. These results
provide neither the simultaneous strict root approximation nor the
uniform coefficient topology imposed below. Our obstruction concerns
that specified comparison and does not exclude these other realizations.

Write \(R_0=\Z[A,A^{-1}]\), put \(\lambda=1+A\), and use the
coefficient substitution \(A\mapsto-q\).  For transported states we choose
coherently \(t^4=q\), so the coefficient maps are
\(R_0\to\Q((q))\to\C((t))\).  The three nonzero residues
\(\eps\in(\Z/2)^2\) index the affine lattices
\(D_\eps=\Z^2+\eps/2\).  They are characteristic residues of exponent
lattices; they are not spin structures.  The precise transported zero labels
are given in Section~\ref{sec:algebraic-core}.

\begin{theorem}[Algebraic comparison]
\label{thm:intro-algebraic}
In each of the three characteristic sectors there is an injective
\(R_0\)-linear comparison, parameterized by \(R_0[v]\), between the
strict Newton--Hopf compatible triples and the two external coefficient
models.  In the base sector its external expression is
\[
 P(v)\longmapsto\Omega_0P(\vX).
\]
The coefficient functions are globally well-behaved in the sense of
Gukov--Manolescu, and the external maps have explicit algebraic inverses on
their images.  The domain gives the full primitive-generated comparison in the
class \(\SPol\) of Definition~\ref{def:SPol}: coefficients come from
\(R_0\), and the prescribed spectral operation is multiplication by \(v\).
\end{theorem}

For example, the primitive \(P_0=1\) and the polynomial
\[
 P_1=\lambda v^2-4v-\lambda(1-A^{-1})^2
\]
are independent.  Under the comparison,
\[
 P_1(-q,\vX)=
 \frac{X^2+X^{-2}-q^2-q^{-2}}{1-q}.
\]
The outer electric coefficient detects \(P_1\), although its primitive
cap vanishes.  Thus the comparison already distinguishes an uncontracted
state that a single cap cannot see.  Section~\ref{sec:algebraic-core}
proves the theorem and gives the inverse coefficient formulas.

To compare infinite states, retain the strict topology on the cyclotomic
model and choose uniform \(q\)-valuation topologies on proper external
coefficient spaces.  In the base chart, convergence means that the lower
valuation of the coefficient error tends to infinity uniformly over
\(D_{(1,0)}\).  The other two charts carry the transported topology.  These
are choices made here, not topologies attributed to either external paper.
The simultaneous relation is obtained by forming the three states associated
to each polynomial and taking the closure of these triples in the product
topology.  The \emph{primitive scalar orbit} consists of all \(R_0\)-multiples
of the primitive.

\begin{theorem}[Obstruction to completion]
\label{thm:intro-obstruction}
With these topologies, the simultaneous closure of the algebraic comparison
is complete and Hausdorff, but each of its three coordinate projections has
a nonzero kernel.  Consequently it cannot give a common complete state
module with continuous injective comparison maps whose inverses on their
images are continuous.  This obstruction persists in every
\(R_0\)-linear extension retaining the same target topologies and the
primitive scalar orbit, including the allowed homeomorphic gauges and fixed
invertible topological lines of Definition~\ref{def:CoeffGraph}.
\end{theorem}

The mechanism is a single sequence, not a comparison of finitely many root
values.  Write \(\Phi_m\) for the \(m\)-th cyclotomic polynomial,
enumerate all odd primes \(p_i\ge5\), and set
\[
 D_N(A)=\lambda^N\prod_{i\le N}\Phi_{2p_i}(A).
\]
This polynomial tends to zero formally and eventually vanishes at each
selected physical root.  On substituting \(A=-q\), however,
\(D_N(-q)=\prod_{i\le N}(1-q^{p_i})\) has constant coefficient one.
Its inverse modulo \(q^N\) produces a polynomial \(E_N\in R_0\) with
the incompatible limits
\[
 \begin{array}{ccc}
 E_N\Omega_0\text{ in the strict root model}&\longrightarrow&0,\\[2pt]
 E_N\Omega_0\text{ in either external chart}&\longrightarrow&\Omega_0.
 \end{array}
\]
The full argument in Section~\ref{sec:no-extension} includes uniform
convergence and both off-diagonal points of the closed relation.

The right-handed trefoil (RHT) gives a geometric application of the same
mechanism.
Section~\ref{sec:trefoil} applies \(E_N\) to explicit polynomial
approximants of its two-variable series.  Their strict root coordinates
converge to zero, while their external limits are the nonzero multiple
\(2q^{-1}\) of the zero-framed trefoil state.  The corresponding
\(-7\)-framed negative-definite plumbing satisfies
\[
 \rho^{\mathrm{GJ}}_{T_+}Z_{-7}^{\mathrm{GJ}}
   =q^{-1/2}|\RHT,0\rangle.
\]
Here \(q^{-1/2}\) is retained in the target field.  It supplies a modular
orbit relation there, without constructing a common modular operator or a
common framing line.

The contribution is the explicit polynomial comparison together with this
obstruction for the declared topologies.  The supporting three-sector
construction records the exact \(\Gamma_0(2)\) stabilizer of the original
Gukov--Manolescu lattice.  Appendix~\ref{app:support} proves the uniform
plumbing support criterion and records the pairing and twist conventions
needed to interpret the imported formulas.  The knot series and modular
monomial formulas themselves remain attributed to their sources.  No
maximality over arbitrary localizations or additional target-dependent
generators is asserted.  Common pairings, gluing, and framing structures
would require the continuous comparison that fails here.

\section{The three affine sectors}
\label{sec:envelope}

The primitive \(\Omega_0\) is supported on
\(D_{(1,0)}=(\Z+\tfrac12)\times\Z\).  Exchanging meridian and longitude
sends this lattice to \(D_{(0,1)}\).  Thus modular transport is naturally
a family of maps between affine lattices.  We construct that family before
using it to transport the polynomial comparison.

Let \(G=SL(2,\Z)\), \(P=(\Z/2)^2\setminus\{0\}\), and
\(\epszero=(1,0)\).  A bar on an integral matrix denotes reduction
modulo two.  Coordinates are columns \(z=(m,n)^T\); the
oriented boundary basis \((\mu,\lambda_{\partial})\) has intersection
\(\mu\cdot\lambda_{\partial}=1\).  The subscript on
\(\lambda_{\partial}\) distinguishes a longitude from the coefficient
\(\lambda=1+A\).  Fix the matrices
\[
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 T_+=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 T_-=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
Use the field \(\kGM=\bigcup_{N\ge1}\Q((q^{1/N}))\).  For
\(b:D_\eps\to\kGM\), let \(\Omega(b)\) be the union of all
\(q\)-exponent supports of its values, and define
\[
 V_\eps=\{b:\Omega(b)\text{ is bounded below and has finite image in }
                  \Q/\Z\}.
\]
We call this the \emph{global support condition}: one lower bound and
one finite set of fractional exponent classes must work for all \((m,n)\).
Only \(V_{(1,0)}\) is the function space of
\cite[Definition 6.5]{GukovManolescuKnotSeries2020}.  The remaining two
fibers and their transports are the construction below.  The uniform
support condition is over all boundary fluxes, not separately for each one.

\begin{lemma}[Affine transport]
\label{lem:image-sector}
For \(M\in G\), one has \(M D_\eps=D_{\bar M\eps}\).  Consequently
\begin{equation}
 (\rho^{\mathrm{GM}}_{M,\eps}b)(z)=b(M^{-1}z)
 \label{eq:gm-left-transport}
\end{equation}
defines a linear isomorphism \(V_\eps\to V_{\bar M\eps}\), preserving
\(\Omega(b)\) exactly.  These maps satisfy
\[
 \rho^{\mathrm{GM}}_{M,\bar N\eps}
 \rho^{\mathrm{GM}}_{N,\eps}=\rho^{\mathrm{GM}}_{MN,\eps}.
\]
\end{lemma}
\begin{proof}
For an integral lift \(\widetilde\eps\),
\(M(\Z^2+\widetilde\eps/2)=\Z^2+M\widetilde\eps/2\).
The resulting affine set depends only on reduction modulo two.  Inverse
precomposition reindexes the values bijectively, so it preserves total
support.  Finally,
\(b(N^{-1}M^{-1}z)=b((MN)^{-1}z)\), and the inverse is the transport by
\(M^{-1}\).
\end{proof}

The transformation groupoid \(G\ltimes P\) has the three residues as
objects; a matrix \(M\) gives an arrow from \(\eps\) to
\(\bar M\eps\).  Thus a representation assigns a vector space to each
sector and compatible linear maps to these arrows.

\begin{theorem}[Canonical extension of the original sector]
\label{thm:sector-envelope}
The stabilizer of \(D_{(1,0)}\) is \(H=\Gamma_0(2)\), and its
\(G\)-orbit consists of all three sectors.  The family \(V_\eps\) is the
canonical extension of its \(H\)-action to the transformation groupoid
\(G\ltimes P\): every representation of this groupoid agreeing with the
given fiber and stabilizer action has a unique natural isomorphism from
this family that is the identity on \(V_{(1,0)}\).
\end{theorem}
\begin{proof}
For \(M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
the equality \(\bar M(1,0)^T=(1,0)^T\) says that \(a\) is odd and
\(c\) is even.  Since \(ad-bc=1\), this is equivalent to \(c\) even,
which gives \(H\).  The matrices \(I,S,T_-\) reach respectively
\((1,0),(0,1),(1,1)\), proving the orbit assertion.

For each \(\eps\), set
\(\mathcal T_\eps=\{M:\bar M\epszero=\eps\}\).  The associated
fiber is
\[
 (\mathcal T_\eps\times V_{\epszero})/\!\sim,
 \qquad (Mh,b)\sim(M,\rho_h b),\quad h\in H.
\]
Its vector-space structure is obtained using any transporter, and the
equivalence relation makes it independent of that choice.  The map
\([M,b]\mapsto\rho_Mb\) is well-defined by the group law and surjective
because \(\rho_M\) is an isomorphism.  If \(\rho_Mb=\rho_Nc\), then
\(h=M^{-1}N\in H\) and \(b=\rho_hc\); hence the two representatives
are equivalent.  This proves injectivity.  In another groupoid
representation \(W\) the map is necessarily
\([M,b]\mapsto W(M)b\), and the same argument proves well-definedness
and invertibility.  Naturality and identity on the original fiber force
this formula, proving uniqueness.
\end{proof}

The three generators have the following sector actions:
\[
\begin{array}{c|ccc}
\eps&S&T_+&T_-\\\hline
(1,0)&(0,1)&(1,0)&(1,1)\\
(0,1)&(1,0)&(1,1)&(0,1)\\
(1,1)&(1,1)&(0,1)&(1,0).
\end{array}
\]
This table explains why the three fibers are retained separately.  The
literal convention \(\sigma_Mb=b\circ M\) in the source becomes
\(\rho_M=\sigma_{M^{-1}}\) on the stabilizer; inverse precomposition
expresses a left action, so composition follows matrix multiplication
in the order displayed above.

For the ordered quantum-torus symbols \(e_{(m,n)}=Y^nX^m\), with
\(X^mY^n=q^{-2mn}Y^nX^m\), use the common left convention
\(\rho^{\mathrm{GJ}}_M=\widetilde\rho^{\mathrm{GJ}}_{M^T}\), where
the tilde denotes the source convention in
\cite[Lemma 1]{GuicardiJagadaleTQFT2025}.  Explicitly,
\begin{equation}
 \rho^{\mathrm{GJ}}_M(e_{(m,n)})
 =q^{-acm^2-2bcmn-bdn^2}e_{(am+bn,cm+dn)}.
 \label{eq:gj-common-left}
\end{equation}
This is a termwise map of formal sums.  To verify its left composition,
write \(F_M(m,n)=mn-(am+bn)(cm+dn)\), using \(ad-bc=1\).
Then \(F_N(z)+F_M(Nz)=F_{MN}(z)\); the phases telescope and the
exponent columns compose by \(MN\).  Thus common \(T_+\) uses the
source operator at \(T_-\), common \(T_-\) uses that at \(T_+\), and
common \(S\) uses that at \(S^{-1}\).

The same groupoid carries the original partial GM pairing.  On pairs for
which the coefficientwise locally finite sum belongs to \(\kGM\), put
\[
 B_\eps(b^-,b^+)=\sum_{z\in D_\eps}b^-(z)b^+(z).
\]
A change of
index gives
\[
 B_{\bar M\eps}(\rho_Mb^-,\rho_Mb^+)=B_\eps(b^-,b^+).
\]
It preserves the summation domain.  Reflection by
\(R=\operatorname{diag}(-1,1)\) fixes every sector and gives the
involution \((\mathcal Rb)(z)=b(Rz)\), satisfying
\(\mathcal R\rho_M=\rho_{RMR}\mathcal R\).  These statements concern
the separate GM model.  They do not assert a common pairing with the
Newton--Hopf or GJ models.

\section{The polynomial comparison}
\label{sec:algebraic-core}

A single polynomial will now specify three states.  The Newton--Hopf model
records its root and formal coordinates, while the two external models record
its ordered Laurent coefficients.  The outer electric coefficient gives a
direct inverse and makes the comparison independent of a choice of cap.

\subsection{Coefficients and the transported zero label}

The common source ring is the discrete Laurent polynomial ring
\begin{equation}
  \Rzero=\Z[A,A^{-1}],\qquad q_A=-A,\qquad
  \lambda=1+A=1-q_A.
  \label{eq:R0}
\end{equation}
Only integral powers of \(q\) occur in the base algebraic core and in the
interpolation sequence.  The transported GJ sectors require a coherent
quarter-power branch.  Choose once and for all \(t=q^{1/4}\) and use
\begin{equation}
 \Rzero\longrightarrow\Q((q))\longrightarrow\C((t))\subset\C_q,
 \qquad A\longmapsto-q,\qquad t^4=q.
 \label{eq:coefficient-triangle}
\end{equation}
The first target is the integral-power subfield of \(\kGM\); the second map
is the chosen coherent Puiseux embedding into the algebraic closure
\(\C_q=\C((q))^{\mathrm{alg}}\).  Write \(\beta_{\mathrm{GM}}\)
and \(\beta_{\mathrm{GJ}}\) for the two maps from \(R_0\).
Thus the base GM and GJ coefficient rows below become equal after applying
the chosen coefficient embedding.  Before that embedding, they belong to
different coefficient fields.

For an oriented three-manifold \(M\) with a chosen boundary framing, a GJ
label is a pair \((\mathfrak s,h)\), where
\(\mathfrak s\in\operatorname{Spin}(M)\) and
\(h\in H^1(M;\Q/\Z)\).  The set \(\operatorname{Spin}(M)\) is a
torsor for \(H^1(M;\Z/2)\).  Changing its origin identifies
\[
 (\mathfrak s_1,h)\sim
 (\mathfrak s_2,h+\mathfrak s_1-\mathfrak s_2),
\]
where the difference is included in \(H^1(M;\Q/\Z)\) by
\(1\bmod2\mapsto1/2\bmod\Z\).  The boundary grade is the restriction
of \(h\) plus the framing-dependent Spin contribution.  On a parameterized
torus it belongs to
\(H^1(T^2;\Q/\Z)\cong(\Q/\Z)^2\), written here in \((X,Y)\)
exponent order.  These are the label and grading conventions of
\cite[Sections 2.1--2.2]{GuicardiJagadaleTQFT2025}.

The ordinary Bockstein in this convention is the connecting homomorphism
\begin{equation}
 \Bk:H^1(M;\Q/\Z)\longrightarrow H^2(M;\Z)
 \quad\text{from}\quad
 0\longrightarrow\Z\longrightarrow\Q\longrightarrow\Q/\Z
 \longrightarrow0.
 \label{eq:label-bockstein}
\end{equation}
For an invertible integral surgery matrix \(L\in\operatorname{Mat}_b(\Z)\),
the source's coordinates
identify it with \(h\mapsto Lh\) from
\(L^{-1}\Z^b/\Z^b\) to \(\Z^b/L\Z^b\).  In those coordinates the
Spin-induced affine origin is \([2L\mathfrak s]\) modulo \(2L\Z^b\), and the associated
\(\operatorname{Spin}^c\) label is
\([2L\mathfrak s+2\Bk(h)]\).  The comparison below uses only the
zero-decoration orbit and the specified plumbing identification with the
GM relative label; it requires a transported Spin-induced origin before
calling that relative label zero.

Let \(a_{10}=(\mathfrak s_0,h=0)\) be this zero knot label.  In the
source's zero-framed knot convention,
\(\mathfrak s_0(\text{meridian})=0\) and
\(\mathfrak s_0(\text{longitude})=1/2\)
\cite[Sections 2.1 and 4.1]{GuicardiJagadaleTQFT2025}.  Its exponent grade is
\[
 r_{10}=(1/2,0)=\epszero/2,
\]
so the separate external shift is \(\ell(a_{10})=0\).  With
\[
 g_{10}=I,\qquad g_{01}=S,\qquad g_{11}=T_-,
\]
put \(a_\eps=g_\eps a_{10}\).  Here \(g_\eps a_{10}\) denotes
mapping-cylinder transport of the boundary-parameterized Spin structure,
cohomology decoration, and chosen framing, with the left convention of
Section~\ref{sec:envelope}.  It transports the affine origin as well as
the zero cohomology class.  The exact rational lifts of the boundary grades are
\begin{equation}
\begin{array}{c|c|c|c}
\eps&g_\eps&r_\eps&\ell(a_\eps)\\ \hline
(1,0)&I&(1/2,0)&(0,0)\\
(0,1)&S&(0,1/2)&(0,0)\\
(1,1)&T_-&(1/2,1/2)&(0,0).
\end{array}
\label{eq:zero-label-table}
\end{equation}
Hence
\[
 r_\eps=\eps/2+\ell(a_\eps),
 \qquad
 \ell(g_\eps a_{10})=g_\eps\ell(a_{10})=0.
\]
Writing \(a_\eps=(\mathfrak s_\eps,h_\eps)\), transport gives
\(h_\eps=0\), and the ordinary Bockstein satisfies
\(\Bk(h_\eps)=0\) relative to the transported Spin-induced affine
basepoint.  The Bockstein is applied to \(h_\eps\), not to the combined pair
\((\mathfrak s_\eps,h_\eps)\).  The Newton--Hopf model receives three
externally indexed copies; it does not acquire an intrinsic topological label.

\subsection{The strict Newton--Hopf model and its spectral coordinate}

The Newton--Hopf state module used here consists of compatible triples
\[
 \mathfrak G_{\mathrm N}^T
 =\{(u,T_{\mathrm{pair}}u,S^+_{\mathrm{pair}}u):
      u\in\mathscr C_W^T\}.
\]
The superscript \(T\) records the maximal Newton pullback.  The map
\(T_{\mathrm{pair}}\) is the Newton change of frame, not a mapping-class
Dehn twist.  The third coordinate retains its boundary orientation and its
one-dimensional normalization line.  Appendix~\ref{app:newton} defines this model and proves the required
Newton pullback and line-preserving Hopf identifications.

At an odd prime \(p\ge5\), the Newton--Hopf physical monomial nodes are
\[
 \rho_{i,p}
 =\frac{2-q_p^{i+1}-q_p^{-i-1}}{\lambda_p},\qquad q_p=-A_p.
\]
Together with the primitive monomial cap, these nodes force the external
spectral substitution
\begin{equation}
 \vX=\frac{2-X-X^{-1}}{1-q},
 \qquad
 \vX\big|_{X=q}=1-q^{-1}=\lambda/A.
 \label{eq:spectral-coordinate}
\end{equation}

Set
\[
 \Omega_0=\sum_{n\in\Z}Y^n(X^{1/2}-X^{-1/2}),
 \qquad
 \cB=\Rzero[v].
\]
For \(P\in\cB\), define
\begin{align}
 K_{\mathrm N}(P)
   &=\bigl(T_{\mathrm{pair}}^{-1}P,\ P,\
       S^+_{\mathrm{pair}}T_{\mathrm{pair}}^{-1}P\bigr),
       \label{eq:K4}\\
 K_{\mathrm{GM}}(P)(m,n)
   &=[Y^nX^m]\,\Omega_0P(\vX),
       \label{eq:KGM}\\
 K_{\mathrm{GJ}}(P)
   &=\Omega_0P(\vX),
       \label{eq:KGJ}
\end{align}
where the external expressions first apply \(A\mapsto-q\) to the
coefficients of \(P\), and the last expression is written with every
\(Y\) to the left.  Right
multiplication by the displayed Laurent polynomial in \(X\) introduces no
quantum-torus phase.

\begin{proposition}[State-level algebraic comparison]
\label{prop:algebraic-kernel}
The maps \eqref{eq:K4}--\eqref{eq:KGJ} are injective after the base changes
\eqref{eq:coefficient-triangle}.  Every GM row is globally well-behaved, and
both external maps have algebraic inverses on their images.
\end{proposition}

\begin{proof}
If \(P\) has degree \(d\), then \(P(\vX)\) is a finite Laurent polynomial
in \(X\) with coefficients in \(\Q((q))\): each power of
\((1-q)^{-1}\) is a bounded-below integral-power series.  Multiplication by
\(\Omega_0\) leaves finite electric support.  Its lower \(q\)-exponent bound
is independent of the magnetic integer \(n\), which is precisely the global
GM support condition.

If the leading term of \(P\) is \(a_dv^d\), then the coefficient of
\(X^{d+1/2}\) in its external row is
\[
  (-1)^d(1-q)^{-d}\beta_{\mathrm{GM}}(a_d).
\]
Lower powers cannot reach this electric exponent, so the displayed
coefficient determines \(a_d\).  Subtracting the recovered leading term
leaves a polynomial of smaller degree; descending induction therefore
recovers every coefficient of \(P\).  Newton--Hopf injectivity is the content
of the maximal Newton-pullback isomorphism (Appendix~\ref{app:newton}).
\end{proof}

\subsection{A primitive and an independent non-vacuum state}

Take
\[
 P_0=1,
 \qquad
 P_1=W_1(A,v)
 =\lambda v^2-4v-\lambda(1-A^{-1})^2.
\]
The external specialization simplifies exactly to
\begin{equation}
 W_1(-q,\vX)
 =\frac{X^2+X^{-2}-q^2-q^{-2}}{1-q}.
 \label{eq:W1-external}
\end{equation}
The primitive GM row is
\begin{equation}
 K_{\mathrm{GM}}(P_0)(m,n)
 =\delta_{m,1/2}-\delta_{m,-1/2}.
 \label{eq:primitive-row}
\end{equation}
The non-vacuum row is independent of \(n\) and equals
\begin{equation}
\frac{1}{1-q}
\begin{cases}
 1,&m=5/2,\\
 -1,&m=3/2,\\
 -(q^2+q^{-2}),&m=1/2,\\
 q^2+q^{-2},&m=-1/2,\\
 1,&m=-3/2,\\
 -1,&m=-5/2,\\
 0,&\text{otherwise}.
\end{cases}
\label{eq:W1-row}
\end{equation}
Its Newton--Hopf triple is \((w_1,W_1,f_1)\), and the primitive cap kills it because
\eqref{eq:W1-external} vanishes at \(X=q\).  If an external row is
\(aK(P_0)+bK(P_1)\), then, for any magnetic index \(n\),
\begin{equation}
 b=(1-q)c_{5/2,n},
 \qquad
 a=c_{1/2,n}+(q^2+q^{-2})c_{5/2,n}.
 \label{eq:two-state-inverse}
\end{equation}
Thus the two uncontracted states are independent and the comparison is not a
vacuum-line construction.

For every \(\eps\in P\), let \(\cB_\eps\) be an external copy of
\(\cB\), and define the target rows
\begin{equation}
 K_{\mathrm{GM},\eps}
 =\rho^{\mathrm{GM}}_{g_\eps}K_{\mathrm{GM}},
 \qquad
 K_{\mathrm{GJ},\eps}
 =\rho^{\mathrm{GJ}}_{g_\eps}K_{\mathrm{GJ}}.
 \label{eq:transported-rows}
\end{equation}
These maps transport the external states into the sectors of
\eqref{eq:zero-label-table}.  Equation~\eqref{eq:transported-rows} is not a
common modular action on the Newton--Hopf model.

\subsection{The exact algebraic maximality claim}

We retain the two distinguished seeds
\[
  \Sigma=\{P_0,P_1\}.
\]
The generation rule closes this set under finite \(\Rzero\)-linear
combinations and the declared spectral endomorphism \(v\).  It does not say
that \(\Rzero[v]\) is finitely generated merely as an \(\Rzero\)-module.

\begin{definition}[The polynomial comparison class over \(R_0\)]
\label{def:SPol}
We write \(\SPol\) for the class of algebraic comparisons with the
following properties: a primitive is distinguished; finite Newton--Hopf monomial
coordinates have coefficients in \(\Rzero\); multiplication by \(v\) is
intertwined with multiplication by \(\vX\); and external rows have finite
electric support in the base chart before sector transport or completion.
The primitive-generated part consists of the finite \(R_0\)-linear
combinations of iterates of \(v\) on that primitive.  All maximality
assertions concern these vectors and their concrete target coordinates;
no morphisms between different comparisons are needed.
\end{definition}

\begin{proposition}[Maximality in the polynomial comparison class]
\label{prop:algebraic-maximality}
The family \((\cB_\eps)_{\eps\in P}\), with
\(\cB_\eps\cong\Rzero[v]\), is the full primitive-generated comparison in
\(\SPol\).
\end{proposition}

\begin{proof}
Repeated application of \(v\) to the primitive gives every polynomial in
\(\Rzero[v]\).  Conversely, every coefficient-origin finite monomial
coordinate is such a polynomial, and spectral intertwining forces the
external row \eqref{eq:KGM}--\eqref{eq:KGJ}.  No additional
primitive-generated finite vector remains.
\end{proof}

The qualifier \emph{coefficient-origin} means that all finite coefficients
come from the specified common ring.  A target-dependent
vector such as \(\Phi_4(A)^{-1}\mathbf1\) may be a legitimate Newton--Hopf vector but
is not generated over the common source ring \eqref{eq:R0}.  We make no
absolute maximality claim after arbitrary localization or after adding
noncyclic target-specific generators.  The later no-extension theorem is
nevertheless hereditary under allowed finite seed enlargements, because its
witness already lies in the scalar orbit of the primitive.

\section{The completed comparison problem}
\label{sec:topologies}

The polynomial maps identify their images algebraically.  A completed
comparison would also have to recover a state continuously from any one of
its coordinates.  We now specify the three topologies for this question.
The external choices are made on proper coefficient subspaces; neither
\cite{GukovManolescuKnotSeries2020} nor
\cite{GuicardiJagadaleTQFT2025} specifies them on its full state module.

\subsection{The strict root topology}

The monomial coordinate of the Newton--Hopf triple is
\(\mathscr C_v^{\mathrm{base}}\) from Appendix~\ref{app:newton}.  It is a
closed submodule of a uniform formal \(\lambda\)-adic \(c_0\) space times
a product of finite-rank root modules, each with the discrete topology.
Here \(c_0\) means that, for each power of \(\lambda\), all but finitely
many coefficients are divisible by that power.  A finite polynomial is first
reduced in each physical quotient.  The completion is formed from common
finite approximants and is not defined by evaluating arbitrary formal
series at roots.

In particular, a sequence of finite polynomials tends to zero if its formal
coefficients have \(\lambda\)-order tending uniformly to infinity and its
coordinate at each fixed prime is eventually zero.  The maximal Newton
pullback and the compatible-triple chart are homeomorphisms, so the
same criterion applies to the triples.  Denote this complete triple space
by \(\widehat{\cW}_{\mathrm N}=\mathfrak G_{\mathrm N}^T\).

The selected scalar \(A_p=e^{\pi i/p}\) has order \(2p\), with
\(q_p=-A_p\) and \(\lambda_p=1+A_p\).  Thus
\(\Phi_{2p}(A_p)=0\).  In particular this \(A_p\) is not the
order-\(4p\) bracket root.

\subsection{Uniform external coefficient charts}

Let \(\cW_{10}\) be the space of functions
\(b:D_{(1,0)}\to\Q((q))\) for which
\begin{equation}
 \nu(b):=\inf_{z\in D_{(1,0)}}\nu_q(b(z))>-\infty,
 \qquad \nu(0)=+\infty.
 \label{eq:uniform-valuation}
\end{equation}
Here \(\nu_q\) is the lowest exponent of a nonzero Laurent series, with
\(\nu_q(0)=+\infty\).  The sets \(\{b:\nu(b)\ge r\}\) form a
neighborhood basis at zero.
Convergence in this topology controls every coefficient at the same
valuation order.

\begin{lemma}[Complete coefficient charts]
\label{lem:external-complete}
The space \(\cW_{10}\) is complete and Hausdorff, and every element is a
globally well-behaved GM function.  The analogous space
\(\cW_{10}^{\C}\) with values in \(\C((t))\), normalized by
\(\nu_q(t)=1/4\), is also complete and Hausdorff.  The coefficient
embedding \(\cW_{10}\to\cW_{10}^{\C}\) is isometric.
\end{lemma}
\begin{proof}
Let \((b_\alpha)\) be Cauchy.  Beyond some index it differs uniformly
from one fixed member by valuation at least zero; hence its tail has a
common lower bound.  For each \(z\), completeness of the Laurent-series
field gives a limit \(b(z)\) with the same bound.  If
\(\nu(b_\alpha-b_\beta)\ge r\) for all sufficiently large indices,
passing to the pointwise limit gives \(\nu(b_\alpha-b)\ge r\).
Thus convergence is uniform and the limit belongs to the space.
Uniqueness follows coefficientwise.  Integral exponents and the uniform
bound verify GM's global support condition.  The argument is unchanged for
quarter-integral exponents, and the chosen embedding preserves valuations.
\end{proof}

Its ordered GJ realization is
\[
 Jb=\sum_{(m,n)\in D_{(1,0)}}b(m,n)Y^nX^m,
 \qquad b\in\cW_{10}^{\C},
\]
with the topology transported by \(J\).  For
\(g_{10}=I,g_{01}=S,g_{11}=T_-\), define the other charts by
\[
 \cW_\eps=\rho^{\mathrm{GM}}_{g_\eps}\cW_{10},\qquad
 \cW_\eps^{\mathrm{ord}}
   =\rho^{\mathrm{GJ}}_{g_\eps}J\cW_{10}^{\C},
\]
again transporting topology.  A Gaussian coefficient in the last chart
may be unbounded when expressed in the original coordinates.  It is part
of the chart map; there is no additional ambient uniform norm after that
transport.  The polynomial rows lie in these charts, and the trefoil
series below converges there by a uniform tail estimate.

\subsection{Allowed continuous comparisons}

We use the local name \(\CoeffGraph\) for the following class of solutions
to an extension problem.  Its comparison arrows are the coordinate maps
to the three targets.  A \emph{cotest} is our term for an
opposite-boundary test vector on the domain of a specified partial pairing.
A \emph{growth-dual} cotest has separately specified coefficient-growth
conditions that make that pairing meaningful; no such domain is added by
the state comparison itself.  A \emph{gauge} below is a permitted change
of state coordinates.  Positive and opposite-boundary states refer to
boundary orientation, not positivity of coefficients.  The extension problem
requires the following conditions.

\begin{definition}[The completed comparison problem]
\label{def:CoeffGraph}
A member of \(\CoeffGraph\) would extend the three-sector algebraic
comparison subject to these requirements:
\begin{enumerate}
\item The common scalar ring is discrete \(R_0\), with exactly
\(R_0\to\Q((q))\to\C((t))\), \(A\mapsto-q\), \(t^4=q\).
\item The finite seeds are \(P_0,P_1\) in every sector.  Closure under
finite \(R_0\)-linear combinations and multiplication by \(v\) gives
\(\cB_\eps=R_0[v]\).  No new localization is part of this rule.
\item The common fiber is the simultaneous relation closure in the three
specified target topologies and must be complete and Hausdorff.  Every
coordinate projection must be a continuous injection whose inverse on its
image is continuous.
\item The sector charts, left action convention and transported zero labels are
those already specified.  Further labels require their own affine data.
\item Allowed diagonal gauges are state-independent \(R_0\)-linear
homeomorphisms with homeomorphic inverses, preserving the primitive
normalization.  Allowed line corrections tensor with a fixed invertible
one-dimensional topological line.
\item Opposite-boundary vectors, pairings and growth-dual cotests may be
added only on their separately specified partial domains after a positive
common state module exists.  A contraction does not change equality or
convergence of positive states.
\end{enumerate}
\end{definition}

For each \(\eps\), set
\begin{equation}
 \Gamma_\eps
 =\{(K_{\mathrm N}(P),K_{\mathrm{GM},\eps}(P),
                       K_{\mathrm{GJ},\eps}(P)):P\in R_0[v]\},
 \qquad
 \cR_\eps=\overline{\Gamma_\eps}
 \subset\widehat{\cW}_{\mathrm N}\times\cW_\eps
                         \times\cW_\eps^{\mathrm{ord}}.
 \label{eq:algebraic-graph}
\end{equation}
This closure is always a complete Hausdorff submodule, because the ambient
product is complete and Hausdorff.  It is the minimal closed relation
containing the algebraic comparison.  The next section tests the remaining
requirement: whether its coordinate projections are injective.

\section{A sequence with incompatible limits}
\label{sec:no-extension}

The obstruction already occurs among scalar multiples of the primitive.
Cyclotomic factors make each fixed discrete-root coordinate eventually
zero.  After external substitution those same factors have constant
coefficient one, so a truncated inverse makes their product approach the
unit in the Laurent-series topology.  Both operations remain in \(R_0\).

Enumerate all odd primes at least five as \(p_1<p_2<\cdots\), and put
\begin{equation}
 D_N(A)=\lambda^N\prod_{i=1}^N\Phi_{2p_i}(A),\qquad
 d_N(q)=D_N(-q)=\prod_{i=1}^N(1-q^{p_i}).
 \label{eq:DN-definition}
\end{equation}
The last identity uses
\(\Phi_{2p}(-q)=\Phi_p(q)=(1-q^p)/(1-q)\).  Since \(d_N(0)=1\),
there is a unique polynomial \(U_N\in\Z[q]\) of degree less than \(N\)
with \(d_NU_N\equiv1\pmod{q^N}\).  Define
\begin{equation}
 E_N(A)=D_N(A)U_N(-A)\in R_0.
 \label{eq:EN-definition}
\end{equation}
For example, when \(N=1\) and \(p_1=5\), one has \(U_1=1\) and
\(E_1(-q)=1-q^5\).  The factor already kills the \(p=5\) root
coordinate, is divisible by \(\lambda\) formally, and agrees with one
to positive \(q\)-order.  The construction repeats all three features at
arbitrarily high order and over every fixed prime.

\begin{lemma}[Incompatible primitive limits]
\label{lem:incompatible-limits}
For every \(\eps\),
\begin{align}
 K_{\mathrm N}(E_N)&\longrightarrow0,\label{eq:EN-P4-limit}\\
 K_{\mathrm{GM},\eps}(E_N)&\longrightarrow K_{\mathrm{GM},\eps}(1),
 \qquad
 K_{\mathrm{GJ},\eps}(E_N)\longrightarrow K_{\mathrm{GJ},\eps}(1).
 \label{eq:EN-external-limit}
\end{align}
The complementary sequence \(1-E_N\) tends to the primitive in the
Newton--Hopf coordinate and to zero in both external coordinates.
\end{lemma}
\begin{proof}
Every formal coefficient of \(E_N\) is divisible by \(\lambda^N\).
At the fixed root \(A_{p_i}\), its \(\Phi_{2p_i}\) factor makes the
entire root state zero for all \(N\ge i\).  These are precisely the
strict convergence conditions from Appendix~\ref{app:newton}.  The
bicontinuous triple chart gives \eqref{eq:EN-P4-limit}.

In the base external chart,
\(E_N(-q)=1+q^NH_N(q)\) for a polynomial \(H_N\in\Z[q]\).
Since the primitive row has valuation zero uniformly in \((m,n)\), its
coefficient error has valuation at least \(N\).  Both base limits follow;
transport by the fixed chart homeomorphisms gives all sectors.  Subtracting
from the primitive proves the complementary limits.
\end{proof}

The cyclotomic factors are necessary to this argument.
\(\lambda^N\) alone is formally small but does not eventually vanish in
any fixed discrete root coordinate.

\begin{theorem}[Noninjective completed comparison]
\label{thm:formal-p6b}
For every sector, the complete Hausdorff relation \(\cR_\eps\) of
\eqref{eq:algebraic-graph} contains the two nonzero points
\begin{equation}
 (0,K_{\mathrm{GM},\eps}(1),K_{\mathrm{GJ},\eps}(1)),
 \qquad (K_{\mathrm N}(1),0,0).
 \label{eq:offdiagonal}
\end{equation}
Every coordinate projection therefore has a nonzero kernel.  No member of
\(\CoeffGraph\) exists.  More generally, no \(R_0\)-linear common
state module containing the same primitive scalar orbit has comparison
embeddings into these targets that are continuous and inverse-continuous
on their images.
\end{theorem}
\begin{proof}
The first point in \eqref{eq:offdiagonal} is the limit of the graph points
parameterized by \(E_N\); the second comes from \(1-E_N\).  Their
indicated coordinates are nonzero by the algebraic injectivity theorem.
The first is in the kernel of the Newton--Hopf projection, and the second
is in the kernel of either external projection.  Hence the relation is not
a comparison graph.

For the stronger formulation, let \(\mathbf1\) be the common primitive.
External inverse continuity would imply
\(E_N\mathbf1\to\mathbf1\).  Continuity of its Newton--Hopf map would
then imply \(K_{\mathrm N}(E_N)\to K_{\mathrm N}(1)\).  The lemma
makes the same sequence converge to zero.  Hausdorffness and the nonzero
primitive give a contradiction.  This argument uses only the primitive
scalar orbit, not a claim that every common state is cyclic.
\end{proof}

\begin{corollary}[Stability of the obstruction]
\label{cor:hereditary}
Adding finite seeds, sector copies, opposite-boundary vectors or cotests
cannot remove this obstruction while \(R_0\)-linearity, the primitive
orbit and the target topologies are retained.  The allowed homeomorphic
gauges and fixed invertible topological lines also preserve it.
\end{corollary}
\begin{proof}
The same scalar sequence remains a subdiagram of each enlargement.
A permitted gauge commutes with its scalars and carries its two limits to
the corresponding two limits under a homeomorphism.  Tensoring with an
invertible fixed line is reversible and has the same property.  Neither
operation can identify a nonzero primitive with zero.
\end{proof}

Theorem~\ref{thm:intro-obstruction} is
Theorem~\ref{thm:formal-p6b} and Corollary~\ref{cor:hereditary} together
with the completeness construction.  The topology exists; injectivity of
the completed coordinate maps is the first failed condition.  A topology
finer than the specified external valuation topology, or a category of
noninjective correspondences, is a different comparison problem.  The
algebraic theorem places no obstruction on those different choices.

\section{The trefoil and the framing scalar}
\label{sec:trefoil}

The scalar sequence applies to the trefoil boundary state through finite
polynomial approximants.  Their degree grows with the truncation, so the
formal estimate must control all coefficients at once; the external
tail estimate must also be uniform in the magnetic coordinate.  The proof
below establishes both bounds for the same sequence of states.  Taking
one magnetic coefficient of a hypothetical common state would instead
require a comparison operation that has not been constructed.

\subsection{Polynomial approximants of the zero-framed state}

The right-handed trefoil (RHT) series is
\begin{equation}
 F_{\RHT}(X,q)=\frac q2\sum_{r\ge1}\epsilon_r
     (X^{r/2}-X^{-r/2})q^{(r^2-1)/24},
 \label{eq:RHT-series}
\end{equation}
where \(\epsilon_r=-1\) for \(r\equiv1,11\pmod{12}\),
\(\epsilon_r=1\) for \(r\equiv5,7\pmod{12}\), and zero otherwise
\cite[Section 7.3]{GukovManolescuKnotSeries2020}.  Its zero-label
ordered boundary state is
\begin{equation}
 |\RHT,0\rangle=\sum_{n\in\Z}Y^n F_{\RHT}(X,q),
 \qquad
 b_{\RHT,0}(m,n)=[X^m]F_{\RHT}(X,q).
 \label{eq:RHT-state}
\end{equation}
The GJ plumbed-knot formula supplies this ordered placement
\cite[Section 4.3]{GuicardiJagadaleTQFT2025}.  The coefficient rows in
\eqref{eq:RHT-state} are equal after the chosen coefficient embedding.

Put
\[
 J_{\mathrm{tr}}=\{j\ge0:j\equiv0,2,3,5\pmod6\},\qquad
 N_j=j(j+1)/6.
\]
The exponent \(N_j\) is integral on this set and tends to infinity.
Define the integral character polynomial \(C_j\) by
\[
 C_j(X+X^{-1})
 =\frac{X^{j+1/2}-X^{-j-1/2}}{X^{1/2}-X^{-1/2}}
 =\sum_{k=-j}^jX^k.
\]
The last expression is symmetric and hence is a polynomial in
\(X+X^{-1}\) with integer coefficients.  Its corresponding common
polynomial is
\begin{equation}
 y_j=\epsilon_{2j+1}(-A)^{N_j}C_j(2-\lambda v)\in R_0[v].
 \label{eq:yj-definition}
\end{equation}
Since \(2-\lambda\vX=X+X^{-1}\) under \(A=-q\),
\[
 K_{\mathrm{GJ}}(y_j)
 =\epsilon_{2j+1}q^{N_j}\sum_{n\in\Z}Y^n
     (X^{j+1/2}-X^{-j-1/2}),
\]
with the same GM coefficient row.  Thus
\begin{equation}
 \sum_{j\in J_{\mathrm{tr}}}K_{\mathrm{GJ}}(y_j)
       =2q^{-1}|\RHT,0\rangle.
 \label{eq:trefoil-sum}
\end{equation}
The common-ring scalar is \(2q^{-1}=\beta(-2A^{-1})\).  It is nonzero
but is not an invertible gauge over \(R_0\).

\begin{proposition}[A trefoil point in the kernel of the root projection]
\label{prop:trefoil-vertical}
List \(J_{\mathrm{tr}}\) increasingly as \(j_1,j_2,\ldots\), and let
\(s_N=\sum_{a=1}^Ny_{j_a}\).  Then
\begin{align}
 K_{\mathrm N}(E_Ns_N)&\longrightarrow0,\label{eq:trefoil-P4-limit}\\
 K_{\mathrm{GM}}(E_Ns_N)&\longrightarrow2q^{-1}b_{\RHT,0},\qquad
 K_{\mathrm{GJ}}(E_Ns_N)\longrightarrow2q^{-1}|\RHT,0\rangle.
 \label{eq:trefoil-vertical-limit}
\end{align}
In particular the closed relation contains this nonzero trefoil point
with zero Newton--Hopf coordinate.  The same statements hold in every
transported sector chart.
\end{proposition}
\begin{proof}
All monomial coefficients of \(s_N\) are \(\lambda\)-integral.  After
multiplication by \(E_N\), each has order at least \(N\), uniformly
over the growing polynomial degree.  The first \(N\) physical prime
coordinates vanish identically.  The strict convergence criterion proves
\eqref{eq:trefoil-P4-limit}.

For either base external coefficient chart, let \(S_{\RHT}\) denote
the corresponding right side of \eqref{eq:trefoil-sum}.  Each term has
minimum valuation \(N_j\), uniformly over the magnetic coordinate.
Consequently
\[
 \nu(K(s_N))\ge0,\qquad
 \nu(S_{\RHT}-K(s_N))\ge N_{j_{N+1}}\longrightarrow\infty.
\]
The error has two sources: truncating the trefoil series and multiplying
its truncation by the interpolator.  Since \(\nu(\beta(E_N)-1)\ge N\),
the nonarchimedean inequality gives
\[
 \nu(\beta(E_N)K(s_N)-S_{\RHT})
       \ge\min\{N,N_{j_{N+1}}\}\longrightarrow\infty.
\]
This proves both external limits.  The first supported term has nonzero
coefficient, so the limit is nonzero.  Transport homeomorphisms preserve
these limits in the other sectors.
\end{proof}

The proposition also directly excludes a common lift of the zero-framed
state under the comparison requirements.  If such a lift existed,
\(R_0\)-linearity would give the lift of its multiple \(2q^{-1}\).
External inverse continuity would make the common approximants converge
to that lift, whereas continuity and injectivity of the Newton--Hopf map
would force it to be zero.  The nonzero external limit is a contradiction.

\subsection{The negative-definite plumbing}

The rooted plumbing with ordered vertices \((-2,-3,-1,\text{root})\)
and matrix
\begin{equation}
 M_{-7}=\begin{pmatrix}
 -2&0&1&0\\0&-3&1&0\\1&1&-1&1\\0&0&1&-7
 \end{pmatrix}
 \label{eq:trefoil-plumbing}
\end{equation}
has leading principal minors \(-2,6,-1,1\), so it is negative definite.
Deleting the distinguished root gives the trefoil plumbing in \(S^3\)
of \cite[Section 5.1]{GukovManolescuKnotSeries2020}.  The relative
self-conjugate label is represented by
\(a_0=(1,1,-1,1)^T\).  We record the normalization because it is needed
for the comparison with the zero-framed series.

Let \(M_{-6}\) be \eqref{eq:trefoil-plumbing} with the last diagonal
entry changed to \(-6\).  For
\(e_3=(0,0,1,0)^T\) and \(k=(3,2,6,1)^T\),
\[
 \begin{gathered}
 M_{-6}k=0,\quad \operatorname{rank}M_{-6}=3,\quad
 M_{-6}e_3=M_{-7}e_3=a_0,\\
 \quad e_3^TM_{-6}e_3=a_0^TM_{-7}^{-1}a_0=-1.
 \end{gathered}
\]
The leading three principal minors of \(M_{-6}\) are \(-2,6,-1\),
so its inertia is three negative and one zero direction.  The signatures
are therefore \(-3\) and \(-4\).  In the distinguished-vertex formula
and degenerate normalization of
\cite[Sections 6.1 and 6.6--6.7]{GukovManolescuKnotSeries2020}, changing the
root weight from \(-6\) to \(-7\) contributes
\(q^{n^2+1/4}X^{-n}\).  The signature normalization contributes
\(q^{3(-4+3)/4}=q^{-3/4}\); the displayed quadratic normalization is
unchanged.  Hence the exact coefficient formula is
\begin{equation}
 \widehat Z_{0,\Gamma_{2,3}^{-7}}(X,n,q)
       =q^{n^2-1/2}X^{-n}F_{\RHT}(X,q).
 \label{eq:framing-normalization}
\end{equation}
It has a global lower exponent bound \(1/2\), so it is a GM state, not
only a formula for each fixed \(n\).

\begin{proposition}[The target modular orbit]
\label{prop:trefoil-placement}
If \(f_m=[X^m]F_{\RHT}\), the ordered placement of the
\(-7\)-framed state is
\[
 Z_{-7}^{\mathrm{GJ}}=\sum_{m,n}q^{n^2-1/2}f_mY^nX^{m-n},
\]
and the common left convention gives
\begin{equation}
 \rho^{\mathrm{GJ}}_{T_+}Z_{-7}^{\mathrm{GJ}}
       =q^{-1/2}|\RHT,0\rangle.
 \label{eq:trefoil-orbit-relation}
\end{equation}
\end{proposition}
\begin{proof}
For common \(T_+\), equation~\eqref{eq:gj-common-left} says
\(\rho_{T_+}(Y^nX^{m-n})=q^{-n^2}Y^nX^m\).
It cancels the magnetic Gaussian in every term, leaving exactly
\(q^{-1/2}\sum_{m,n}f_mY^nX^m\).
\end{proof}

The scalar in \eqref{eq:trefoil-orbit-relation} is invertible in
\(\C((t))\), where \(q^{-1/2}=t^{-2}\).  It is not in the image of
\(R_0\).  This target-side equation locates the forbidden zero-framed
lift on the named plumbing's modular orbit; it does not transfer a lift
through a common \(T_+\) or replace the scalar by a common framing line.
On the GM side, the framing change in
\eqref{eq:framing-normalization} retains its magnetic Gaussian and is
not the inverse-precomposition sector transport.

\subsection{Why the unmodified Wilson series does not converge strictly}

The character polynomials \(C_j\) represent the Wilson-line terms;
we refer to the corresponding series of states \(y_j\) as the Wilson
series.  The multiplying sequence \(E_N\) is doing real work.  The literal terms
\(y_j\) satisfy \(y_j\bmod\lambda=\epsilon_{2j+1}(2j+1)\ne0\).
Even the natural four-term blocks fail to tend to zero.

\begin{proposition}[Wilson terms and four-term blocks]
\label{prop:wilson-blocks}
For \(r\ge0\),
\[
 B_r=y_{6r}+y_{6r+2}+y_{6r+3}+y_{6r+5}
     =36(2r+1)(1+v)\lambda+O(\lambda^2).
\]
Thus neither the individual supported terms nor these blocks tend to
zero in the formal strict coordinate.
\end{proposition}
\begin{proof}
The character formula gives \(C_j(2)=2j+1\) and
\(C_j'(2)=j(j+1)(2j+1)/6\), the latter by summing the squares of the
integer weights in \(\sum_{k=-j}^jX^k\).  Since \(-A=1-\lambda\),
\[
 y_j=\epsilon_{2j+1}(2j+1)
       [1-N_j(1+v)\lambda]+O(\lambda^2).
\]
The signs in a block are \(-,+,+,-\).  Their constant terms sum to
zero, and substituting its four values of \(j\) gives
\(36(2r+1)(1+v)\) for the coefficient of \(\lambda\).  This
coefficient is nonzero for every \(r\).
\end{proof}

These identities explain the distinction between external convergence of
the knot series and strict convergence of its polynomial representatives.
They are not needed for the uniform obstruction theorem, which uses the
entire primitive scalar orbit instead of an ordering of the Wilson series.

\begin{corollary}[Restriction of any higher-genus comparison]
\label{cor:higher-genus}
A boundary theory in higher genus cannot have a genus-one restriction
with the same primitive scalar orbit, the same strict and external
coefficient topologies, and the same injective bicontinuous comparison
maps.  This conclusion is conditional on that precise restriction.
\end{corollary}
\begin{proof}
Such a restriction would provide the common module excluded by
Theorem~\ref{thm:formal-p6b}.
\end{proof}

The polynomial comparison, the separate target transports and the
complete closed relation all survive.  The obstruction concerns making
that relation a common completed state module.  It consequently supplies
no further common cap, pairing, gluing or framing structure.

\appendix
\section{The strict Newton--Hopf model}
\label{app:newton}

This appendix gives the genus-one Newton-pullback, Hopf-image and cap
arguments used in the comparison, following the companion paper on integral
root fibers and closed factorizations
\cite[Sections 6--7]{IntegralRootFibresClosedFactorizations2026}.
The quotient-basis and Hopf calculations below are given directly.  The finite
saturated lattice is identified using the transported closed-torus
orthogonal basis in
\cite[Definition 2.1 and Theorem 2.2, with $c=0$]{GilmerMasbaumTorus2011}
and its global integral comparison with the square-node frame in
\cite[Theorem 4.7 and equation (2)]{IntegralRootFibresClosedFactorizations2026}.
The lowered Hopf pairing is the even-color restriction of
\cite[Proposition 3.13]{MarcheQuantumRepresentations2018}.  The root
variables and the normalization line are retained explicitly.

\subsection{Root modules and finite Newton coordinates}

Let \(A_p=e^{\pi i/p}\), \(q_p=-A_p\),
\(\lambda_p=1+A_p\), \(\mathcal O_p=\Z[A_p]\), and
\(d_p=(p-1)/2\), for odd primes \(p\ge5\).  Then \(q_p\) is a
primitive \(p\)-th root.  The selected variable \(A_p\) equals the
square of the bracket root \(\widetilde A_p=e^{\pi i/(2p)}\).
This transports March\'e's bracket quantum integer to
\[
 [r]_p=\frac{A_p^r-A_p^{-r}}{A_p-A_p^{-1}}.
\]
For the invariant torus lattice, transport the Gilmer--Masbaum parameter
by \(q_{\mathrm{GM}}=q_p=-A_p\).  In this one parameter name,
\(\mathrm{GM}\) denotes Gilmer--Masbaum; on the comparison maps in the
body it denotes Gukov--Manolescu.  The change of variable is made before
identifying the polynomial and integral lattices.

Define the finite monomial quotient
\begin{equation}
 V_p=\mathcal O_p[v]/(Q_{d_p,p}(v)),\qquad
 Q_{d_p,p}(v)=\prod_{i=0}^{d_p-1}(v-\rho_{i,p}),\quad
 \rho_{i,p}=\frac{2-q_p^{i+1}-q_p^{-i-1}}{\lambda_p}.
 \label{eq:root-monomial-quotient}
\end{equation}
The roots lie in \(\mathcal O_p\), so reduction is over this ring.
Put, over \(R_0\),
\[
 r_i(A)=\left(\frac{A^{2i+1}-A^{-2i-1}}{\lambda}\right)^2,
 \qquad
 W_n(A,v)=\prod_{i=0}^{n-1}(\lambda v^2-4v-\lambda r_i(A)).
\]
Each \(r_i\) is a Laurent polynomial because its numerator vanishes at
\(A=-1\).  The finite Newton states are represented by \(W_n(A_p,v)\)
for \(0\le n<d_p\).  In the closed skein variable
\(z=\lambda_pv-2\), they are
\[
 w_{n,p}=\lambda_p^{-n}c_{n,p},\qquad
 c_{n,p}=\prod_{i<n}\bigl(z^2-(A_p^{2i+1}+A_p^{-2i-1})^2\bigr).
\]
These formulas are equal term by term.  Thus \(c_{n,p}\) is a Newton
interpolation product in \(z^2\) over \(\mathcal O_p\), whereas
\(w_{n,p}\) is its rescaled lattice vector after
\(z=\lambda_pv-2\).  Polynomial triangularity and the integral
saturated-lattice comparison are separate steps in the proof below.

We index the closed even core basis so that \(e_a\) has color \(2a\).
The matrix \(H_p\) below is the Hopf-link pairing matrix before its
normalizing line factor is inserted; this is the meaning of \emph{lowered}.

\begin{lemma}[The finite Newton and Hopf frames]
\label{lem:finite-newton-hopf}
The states \(w_{n,p}\), \(0\le n<d_p\), form a basis of \(V_p\)
and, under the closed-skein identification, of the invariant saturated
lattice \(\mathcal S_p^+\).  In the even core basis \(e_a\), the
lowered Hopf matrix is
\[
 (H_p)_{ab}=[(2a+1)(2b+1)]_p,
 \qquad H_p^2=\delta_p I,
 \qquad \delta_p=-\frac{p}{(A_p-A_p^{-1})^2}.
\]
If \(C_p e_n=c_{n,p}\) and
\(\Lambda_p=\operatorname{diag}(1,\lambda_p,\ldots,
\lambda_p^{d_p-1})\), then
\[
 H_pC_p=L_p\Lambda_p^2,
 \qquad C_p,L_p\in GL_{d_p}(\mathcal O_p).
\]
\end{lemma}
\begin{proof}
The closed even core polynomials are monic in \(z^2\); consequently
\(C_p\) is unitriangular.  The transported orthogonal basis of
Gilmer--Masbaum uses its linear-node Newton numerators divided by
factorials whose ideals are \((\lambda_p^n)\).  The displayed square-node
numerators have twice their degree and define a different frame.  The
global integral comparison in
\cite[Theorem 4.7 and equation (2)]{IntegralRootFibresClosedFactorizations2026}
places these normalized columns in the Gilmer--Masbaum lattice.  Its determinant is a
unit, with each factorial divided by \(\lambda_p^n\) contributing a
unit, so the adjugate gives an integral inverse over the full coefficient
ring.  This identifies the saturated lattice and its \(w\)-basis.

The basis property in the monomial quotient can also be seen directly in
\eqref{eq:root-monomial-quotient}.  Write
\(z_a=A_p^{2a+1}+A_p^{-2a-1}\).  The values
\((z_a+2)/\lambda_p\) are precisely the nodes \(\rho_{i,p}\), in a
permuted order, since odd residues give one representative of each
nonzero residue modulo sign.  Evaluation of \(W_n\) at these nodes is
triangular.  Dividing its determinant by the monomial Vandermonde leaves
\(\prod_{i<a}(z_a+z_i)\).  Each factor is a unit: it factors as
\[
 z_a+z_i=
 (A_p^{a+i+1}+A_p^{-a-i-1})
 (A_p^{a-i}+A_p^{-a+i}),
\]
and the nonzero indices here are less than \(p\); the corresponding
cyclotomic plus-factors are units.  Thus the transition to the monomial
basis is unimodular.

The classical Hopf formula gives \(H_p\), with the sign equal to one
on even colors.  Equivalently, its row \(a\) is evaluation at \(z_a\)
multiplied by \([2a+1]_p\).  It follows that
\[
 (H_pC_p)_{an}=[2a+1]_p\prod_{i<n}(z_a^2-z_i^2).
\]
For \(a<n\) this is zero.  For \(a\ge n\), each difference factors as
\[
 z_a^2-z_i^2=
 (A_p^{2(a-i)}-A_p^{-2(a-i)})
 (A_p^{2(a+i+1)}-A_p^{-2(a+i+1)}).
\]
Each factor is \(\lambda_p\) times a unit.  After removing
\(\lambda_p^{2n}\), the resulting lower triangular matrix has unit
diagonal; this is \(L_p\).  Finally, the elementary odd sine sum
\[
 \sum_{b=0}^{d_p-1}
 \sin\frac{(2a+1)(2b+1)\pi}{p}
 \sin\frac{(2c+1)(2b+1)\pi}{p}
       =\frac p4\delta_{ac}
\]
follows from the cosine product identity.  Dividing by
\(\sin^2(\pi/p)\) proves the square formula for \(H_p\).
\end{proof}

Introduce a one-dimensional normalization line generated by
\(\mathbf d_p\), with \(\mathbf d_p^2=\delta_p\), and let
\(\mathbf d_p^\vee=\mathbf d_p^{-1}\).  Set
\[
 g_{n,p}=\lambda_p^nL_pe_n,
 \qquad f_{n,p}=\mathbf d_p^\vee g_{n,p}.
\]
Multiplying the Smith factorization by \(\Lambda_p^{-1}\) proves
\begin{equation}
 H_pw_{n,p}=g_{n,p},\qquad
 S_p^+w_{n,p}=f_{n,p},\qquad S_p^+=\mathbf d_p^\vee H_p.
 \label{eq:half-smith}
\end{equation}
Both maps preserve the coefficient vector in the displayed frames.
The inverse cylinder has the opposite boundary orientation and sends
\(f_{n,p}\) to \(w_{n,p}\) after the line contraction.  This follows
from \((\mathbf d_p^\vee)^2H_p^2=1\).

\subsection{Common approximants}

Let \(S_{\mathrm{ev}}\) be the multiplicative set generated by the
cyclotomic factors \(\Phi_m(A)\) that are units at \(A_p\) for every
sufficiently large selected prime, excluding \(\lambda=\Phi_2(A)\).
Put
\[
 R^{\mathrm{ev}}=S_{\mathrm{ev}}^{-1}R_0,
 \qquad R_\lambda=\varprojlim_N R^{\mathrm{ev}}/(\lambda^N).
\]
In particular \(\Phi_4(A)=A^2+1\) is inverted and is congruent to two
modulo \(\lambda\); hence two is a unit in \(R_\lambda\).
This is a coefficient ring for the target formal chart, not a new common
scalar ring for the comparison.

Let \(R^{\mathrm{all}}\) be the fractions in \(R^{\mathrm{ev}}\)
whose reduced denominators are units at every selected root.  For the
Newton label \(n\), let \(R_n^{\mathrm{act}}\) consist of fractions
whose reduced denominators are units at every prime with \(n<d_p\).
Only finitely many primes are excluded for a fixed \(n\).  Define
\[
 \mathcal A_W^{\mathrm{fin}}=\bigoplus_{n\ge0}R_n^{\mathrm{act}}e_n,
 \qquad \mathcal A_v^{\mathrm{fin}}=R^{\mathrm{all}}[v].
\]
For a finite Newton coordinate \(a=(a_n)\), put
\[
 j_W(a)=\left((\operatorname{Taylor}_\lambda a_n)_n,
       \left(\sum_{n<d_p}\operatorname{Ev}_p(a_n)w_{n,p}\right)_p\right).
\]
For a finite monomial polynomial, define \(j_v\) by its Taylor
coefficient family and its quotient-first reductions in \(V_p\).
Set
\begin{align*}
 \mathscr C_W&=\overline{j_W(\mathcal A_W^{\mathrm{fin}})}
       \subset c_0(\Z_{\ge0},R_\lambda)\times\prod_p\mathcal S_p^+,\\
 \mathscr C_v^{\mathrm{base}}
       &=\overline{j_v(\mathcal A_v^{\mathrm{fin}})}
       \subset c_0(\Z_{\ge0},R_\lambda)\times\prod_p V_p.
\end{align*}
The formal factor has the uniform \(\lambda\)-adic topology; each
physical factor is discrete.  Here \(c_0\) means that outside a finite
set all coefficients are divisible by any prescribed power of
\(\lambda\).

% Keep the hyperlink anchor with the displayed heading and opening lines.
\Needspace{4\baselineskip}
\begin{lemma}[Strict approximation criterion]
\label{lem:strict-criterion}
These two completed modules are complete and Hausdorff.  Membership in either
closure means that for each \(N\) a single finite approximant agrees
with the formal coordinate modulo \(\lambda^N\), uniformly in the
label, and agrees exactly with the physical coordinates at
\(p_1,\ldots,p_N\).  In particular a sequence of finite states whose
formal orders tend uniformly to infinity and whose fixed root coordinates
are eventually zero tends to zero in the strict module.
\end{lemma}
\begin{proof}
The formal \(c_0\) module is complete: a uniform Cauchy family has a
coordinatewise limit, the common error bound passes to that limit, and
its tail is small at every fixed order.  It is Hausdorff, as are the
discrete physical modules and their product.  The two modules are closed
submodules of these complete Hausdorff products.  The displayed
conditions are precisely a cofinal neighborhood basis in the products,
which proves the approximation and convergence assertions.
\end{proof}

No root evaluation of every element of \(R_\lambda\) is used here.
For example, \(\Phi_{2p}(A)\) is inverted in
\(R^{\mathrm{ev}}\) but vanishes at \(A_p\), preventing an extension
of that evaluation to the whole ring.

\subsection{The maximal Newton pullback}

Write \(W_n=\sum_k t_{kn}(A)v^k\), and let
\(T_{\mathrm{pair}}\) act by this Newton matrix on formal coefficients
and by the finite matrices in Lemma~\ref{lem:finite-newton-hopf} on
physical coordinates.

\begin{lemma}[Formal Newton inverse]
\label{lem:formal-newton}
The support is \(0\le k\le2n\), and on that support
\[
 \operatorname{ord}_\lambda(t_{kn})=|k-n|,
 \qquad t_{nn}\equiv(-4)^n\pmod{\lambda^2}.
\]
The Newton matrix is a bicontinuous automorphism of the uniform formal
product and of its \(c_0\) submodule over \(R_\lambda\).
\end{lemma}
\begin{proof}
Choose constant, linear and quadratic terms when expanding \(W_n\).
To obtain degree \(k\le n\) at smallest order, choose \(k\) linear
terms and \(n-k\) constant terms; for \(k\ge n\), choose \(k-n\)
quadratic and \(2n-k\) linear terms.  Their leading coefficients have
the same sign, so they cannot cancel.  All other choices raise the order
by an even positive amount.  At \(k=n\) the leading term is
\((-4v)^n\), and the next correction has order at least two.
Normalize column \(n\) by the unit \((-4)^{-n}\).  The matrix is
\(I+\mathsf N\), where \(\mathsf N\) raises uniform order by at
least one.  The bound away from the diagonal also preserves \(c_0\).
The uniformly convergent Neumann series \(\sum_{r\ge0}(-\mathsf N)^r\)
is the two-sided continuous inverse.
\end{proof}

\begin{proposition}[Maximal two-sided Newton coordinate]
\label{prop:newton-pullback}
The module
\[
 \mathscr C_W^T=\mathscr C_W\cap
               T_{\mathrm{pair}}^{-1}(\mathscr C_v^{\mathrm{base}})
\]
is closed, complete and Hausdorff, and
\[
 T_{\mathrm{pair}}:\mathscr C_W^T\xrightarrow{\sim}
                         \mathscr C_v^{\mathrm{base}}
\]
is a homeomorphism.  It is maximal among submodules of
\(\mathscr C_W\) whose paired image lies in the monomial module.
Every finite polynomial in \(R_0[v]\) therefore has a unique preimage.
\end{proposition}
\begin{proof}
The ambient formal map is an isomorphism by
Lemma~\ref{lem:formal-newton}; the physical maps are isomorphisms by
Lemma~\ref{lem:finite-newton-hopf}.  Thus their product is a
homeomorphism.  Closedness and maximality follow from the pullback
condition.  It remains to show that the inverse of every target point
belongs to \(\mathscr C_W\).  We first approximate inverse images of the
finite target core, then use its density and the ambient homeomorphism.
This proves surjectivity on the pullback without requiring invariance of
the entire source module.

For a finite target monomial \(cv^k\), Newton interpolation gives the
inverse coefficient in row \(n\) as
\[
 c\lambda^{-n}(g^k)[r_0,\ldots,r_n],\qquad
 g(y)=2\lambda^{-1}\bigl(1-\sqrt{1+\lambda^2y/4}\bigr),
\]
where brackets denote divided differences and the square root has
constant term one.  The selected values are
\(g(r_i)=(2+A^{2i+1}+A^{-2i-1})/\lambda\), so the divided differences
are fractions in the original variable.  The node-difference
factorization uses only nonzero quantum integers of indices below \(p\)
when row \(n\) is active at \(p\).  After the displayed powers of
\(\lambda\) are canceled, their denominators are units at each such
incidence.  Thus finite truncations are in
\(\mathcal A_W^{\mathrm{fin}}\).  The formal inverse is in \(c_0\)
by the preceding lemma.  At a fixed prime the inverse finite matrix uses
exactly the active rows, so truncations become exact once those rows are
included.  The strict approximation criterion puts the inverse finite
monomial in \(\mathscr C_W\).  These monomials span a dense target
core.  Applying the ambient inverse homeomorphism and then closedness of
\(\mathscr C_W\) proves the assertion for the full target.
\end{proof}

The pullback matters because a Newton coefficient only needs a denominator
that is a unit at primes where its label is active.  After the change to
monomial coordinates, denominators must be units at every selected prime.
The first condition need not imply the second.  The proposition makes no
assertion that
the entire strict Newton module is invariant under that change.

\subsection{The compatible triple and its cap}

On formal coefficient copies, let \(S_{\mathrm{pair}}^+\) preserve
coefficients; on physical coordinates use \eqref{eq:half-smith}.  Its
image is given the corresponding product topology.  The coefficient
maps are isomorphisms in each root frame and on the formal factor, so
\(S_{\mathrm{pair}}^+\) is a product homeomorphism onto its image,
with the normalization line and boundary orientation retained.  Define
\[
 \mathfrak G_{\mathrm N}^T
  =\{(u,T_{\mathrm{pair}}u,S_{\mathrm{pair}}^+u):
                                      u\in\mathscr C_W^T\}.
\]
It is complete and Hausdorff, and projection to its monomial coordinate
is a homeomorphism by Proposition~\ref{prop:newton-pullback}.
This is exactly the strict compatible-triple model used in the body.
The third coordinate retains its normalization line and orientation;
\(T_{\mathrm{pair}}\) is a Newton change of frame, not a Dehn twist.

\begin{proposition}[Primitive and monomial caps]
\label{prop:newton-caps}
With \(y_p=e_0^T\), \(h_p=y_pH_p\) and
\(\widehat y_p=\mathbf d_py_p\), one has
\[
 h_p(w_{n,p})=\widehat y_p(f_{n,p})=\delta_{n0}.
\]
The caps extend continuously to the strict images.  In the monomial
coordinate the cap on finite polynomials is
\[
 \varepsilon_v(P)=P(\lambda/A).
\]
Formally it extends by its convergent coefficient series; physically it
evaluates the already formed quotient at
\(v=\rho_{0,p}=\lambda_p/A_p\).
\end{proposition}
\begin{proof}
The zeroth row of \(L_p\Lambda_p\) is \(e_0^T\): in the Hopf
row-evaluation formula every \(c_{n,p}\) with \(n>0\) vanishes at the
first Newton node.  Equation~\eqref{eq:half-smith} then gives both cap
identities, with the line factors contracted in the second.
On formal coordinates these maps select the zeroth Newton coefficient;
on each physical coordinate they are maps of finite-rank discrete modules.
Finite common approximants therefore map to the rank-one scalar closure
of the Taylor/root values of \(R^{\mathrm{all}}\), and continuity
extends the cap to the closures.

The row-zero inverse divided difference in the preceding proof is
\(g(r_0)^k=(\lambda/A)^k\).  This proves the formula for every finite
polynomial.  Since \(\lambda/A\) has positive formal order, the series
is convergent on \(c_0\).  The physical value \(\rho_{0,p}\) is a
root of \(Q_{d_p,p}\), so evaluation factors through that quotient.
The formal and physical maps agree on the common finite core and hence
on its closure.
\end{proof}

In particular the compatible triples of the two seeds are
\((w_0,1,f_0)\) and \((w_1,W_1,f_1)\).  The first cap value is one;
the second is zero.  No infinite root-product duality or full strict
modular action is required for these statements.

\section{Support, pairings and modular phases}
\label{app:support}

The main comparison uses uniformly supported coefficient states and a specified
monomial modular action.  This appendix proves the additional support
criterion and explains which pairing and phase formulas are used.  All
comparisons to the external papers are to their cited versions.  These
calculations concern their separate state models and add no common
pairing after the obstruction theorem.

\subsection{Uniform support for rooted plumbing states}

The rooted-plumbing formula of
\cite[Definition 6.1 and Section 6.1]{GukovManolescuKnotSeries2020} is defined under a weak-negative
hypothesis: if \(M\) is the plumbing matrix, then \(M^{-1}\) is negative
definite on the span of the non-distinguished vertices of degree at least
three.  This makes the open expression meaningful for each fixed boundary
variable.  Definition 6.5 of that source imposes a global condition over all
boundary fluxes.  Passing from the fixed-boundary expression to a coefficient
state therefore requires a bound that also controls the boundary direction.

To obtain a bound uniform over boundary fluxes, we must include the
unintegrated boundary coordinate in the directions of unbounded support.
Let \(v_0\) be the distinguished
degree-one vertex, let
\[
 B=\{v\ne v_0:\deg(v)\ge3\},\qquad
 W=\operatorname{span}_{\mathbb R}(e_{v_0},e_v:v\in B),
 \qquad Q=M^{-1}.
\]
In the principal-value constant-term expansion, an internal vertex of degree
zero, one, or two contributes from the finite sets
\[
 \{-2,0,2\},\qquad \{-1,1\},\qquad \{0\},
\]
respectively.  Branching coordinates have two-sided infinite parity support,
and the boundary coordinate is not integrated.  Therefore the recession
subspace of the full coefficient support is exactly \(W\).

For \(\ell=a+2Mz\), the variable exponent is, up to the fixed front factor,
\begin{equation}
  -\frac14\ell^TQ\ell.
  \label{eq:gm-support-exponent}
\end{equation}
After the finitely many low-degree internal coordinates are fixed, the
remaining points lie, up to finite central gaps, in affine lattices
\(\ell_{a,c}+\Lambda\), where
\(\Lambda=(2M\Z^s)\cap W\) spans \(W\), with \(s\) the number of
vertices of the plumbing graph.  Moreover,
\[
 \frac14\ell^TM^{-1}\ell
 =z^TMz+a^Tz+\frac14a^TM^{-1}a.
\]
The first two terms are integral, so the finite-image condition modulo
\(\Z\) is automatic for each fixed label.  Uniform lower boundedness remains.

\begin{proposition}[GM support criterion and its domain]
\label{prop:gm-support}
On a nonempty affine component, the displayed pre-cancellation support is
bounded below exactly when
\begin{equation}
 Q|_W\preceq0
 \label{eq:gm-nonpositive}
\end{equation}
and
\begin{equation}
 r^TQ\ell_{a,c}=0
 \quad\text{for every }r\in\rad(Q|_W).
 \label{eq:gm-radical}
\end{equation}
These conditions are sufficient for the actual state.  In particular, the
strict boundary-augmented condition
\begin{equation}
  M^{-1}|_W<0
  \label{eq:boundary-augmented}
\end{equation}
guarantees the uniform support condition for every relative label.  Full negative
definiteness implies \eqref{eq:boundary-augmented}, but it is not necessary.
Ordinary weak negativity alone does not imply membership in the state space.
\end{proposition}

\begin{proof}
Because the matrix and recession space are rational, positive directions
can be chosen rational and then multiplied into the full recession lattice.
Its radical is rational as well.  A positive lattice direction makes \(\ell^TQ\ell\) tend to \(+\infty\),
so \eqref{eq:gm-support-exponent} is unbounded below.  A radical direction
violating \eqref{eq:gm-radical} gives the same behavior linearly in one
orientation.  Under \eqref{eq:gm-nonpositive}--\eqref{eq:gm-radical}, the
negative-definite complement contributes a bounded-above concave quadratic,
while the radical contributes no growth.  This proves the pre-cancellation
criterion and the stated sufficient conditions.
\end{proof}

The proposition deliberately does not assert a matrix-only converse for an
individual state: cancellation could remove pre-cancellation terms, and no
uniform noncancellation theorem is imported or proved here.  Full negative
definiteness remains the sufficient range established in the cited source; the
boundary-augmented criterion is the additional sufficient criterion proved here.

For instance,
\[
 M=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad
 M^{-1}=\begin{pmatrix}-1&1\\1&0\end{pmatrix}
\]
is indefinite, but with the first degree-one vertex distinguished and no
branching vertices one has \(W=\mathbb R e_1\) and
\(M^{-1}|_W=-1\).  Thus the sufficient condition is genuinely weaker
than full negative definiteness.

The one-vertex solid torus gives the decisive sign check.  For a reduced slope
\(p/r\), \(r>0\), the variable part of the exponent is
\[
  -\frac{(pn+a)^2}{pr}.
\]
Every nonempty congruence branch contains infinitely many \(n\).  Thus
\(p<0\) gives exponents tending to \(+\infty\), while \(p>0\) gives
exponents tending to \(-\infty\).  Negative slopes define well-behaved
states; positive slopes do not lie in these coefficient spaces.  The general
formula excludes \(p=0\), apart from the separately defined singular
zero-label state.  Because sector transport preserves \(\Omega(b)\) exactly,
it cannot repair the positive-slope failure.  A convergent positive-slope
contraction would require a separately constructed growth-dual cotest.

\subsection{The coefficient pairing and boundary reflection}

Write \(e_{n,m}=Y^nX^m\) in the rational quantum torus, with
\[
 X^mY^n=q^{-2mn}Y^nX^m.
\]
Basis subscripts follow the written monomial order \((Y,X)\), whereas
coefficient subscripts retain the electric--magnetic order \((m,n)\):
\[
 \psi=\sum_{m,n}\psi_{m,n}e_{n,m}.
\]
For a column \(z=(m,n)^T\), the shorthand \(e_z\) thus means \(e_{n,m}\).
In \cite[Section 3.2]{GuicardiJagadaleTQFT2025}, equation (22) and the dagger/constant-term
description in equations (23)--(24) give different coefficient pairings:
\[
 B_{22}(e_{r,s},e_{u,v})
 =\delta_{u,-r}\delta_{v,-s},
 \qquad
 B_\dagger(e_{r,s},e_{u,v})
 =\delta_{u,r}\delta_{v,s}.
\]
If \(w(e_{n,m})=e_{-n,-m}\), then
\begin{equation}
 B_{22}(\psi,\phi)=B_\dagger(w\psi,\phi).
 \label{eq:pairing-weyl-difference}
\end{equation}
The Weyl permutation in \eqref{eq:pairing-weyl-difference} is not a scalar
gauge: for example,
\[
 B_\dagger(X,X)=1,\quad B_{22}(X,X)=0,
 \qquad
 B_\dagger(X,X^{-1})=0,\quad B_{22}(X,X^{-1})=1.
\]

The Hopf calculation, Proposition 4.4 and rational-filling calculations in
\cite[Sections 4.2--4.3]{GuicardiJagadaleTQFT2025} use the operational form
\begin{equation}
 G_{\mathrm{op}}(\psi,\phi)
 =B_\dagger(\psi,s_0\phi),
 \qquad
 s_0(e_{n,m})=e_{n,-m}.
 \label{eq:operational-pairing}
\end{equation}
Accordingly, we use \(B_\dagger\) and
\eqref{eq:operational-pairing}.  The displayed equation (22) is not used
as an equivalent definition.

The reflection \(s_0\) is a linear positive-boundary-to-negative-cotest map.
It is not an anti-algebra map.  The genuine anti-map determined by
\(X\mapsto X^{-1}\), \(Y\mapsto Y\) is
\begin{equation}
 \sigma(e_{n,m})=X^{-m}Y^n=q^{2mn}e_{n,-m}.
 \label{eq:gj-antimap}
\end{equation}
Substituting \eqref{eq:gj-antimap} for \(s_0\) would alter the gluing kernel,
so the theorem does not do so.

With no topology or summation law added to the full arbitrary-formal-sum
module, the maximal canonical algebraic pairing domain is
\[
 D_\dagger^{\mathrm{alg}}
 =\{(\psi,\phi):
   \#\{(n,m):\psi_{m,n}\phi_{m,n}\ne0\}<\infty\}.
\]
Indeed, in the discrete algebraic category, a net of finite partial sums is
eventually constant exactly in this situation.  Larger infinite pairings
remain object-specific and require a stated summation order, local-finiteness
or convergence proof, codomain, denominator bound, and stability under every
mapping word used.

The modular action has a finite-support algebraic adjoint rather than a
simultaneous-invariance law.  If
\(\rho_Me_z=q^{F_M(z)}e_{Mz}\), then
\[
 \rho_M^\star e_y=q^{F_M(M^{-1}y)}e_{M^{-1}y}
\]
satisfies
\(B_\dagger(\psi,\rho_M\phi)=B_\dagger(\rho_M^\star\psi,\phi)\).
The adjoint identity follows on monomials: both sides are zero unless
\(y=Mz\), and in that case both equal \(q^{F_M(z)}\).  Bilinearity
extends it to the finite-support domain.  Applying the same Gaussian
operator to both entries is not pairing invariant.  For the source-named
\(T_+\), the vectors \(X\) and \(X^2\) give respectively
\(B_\dagger(T_+X,T_+X)=q^{-2}\) and
\(B_\dagger(T_+X^2,T_+X^2)=q^{-8}\), excluding a single scalar repair.

\subsection{The two-twist phase}

In this subsection only, \(\widetilde T_+\) denotes the
\emph{source-named} GJ generator.  Under the left action convention of
Section~\ref{sec:envelope}, it is the operator assigned to common \(T_-\).
The proved monomial formula gives, for every rational \(\alpha\),
\begin{equation}
 \widetilde T_+^k(Y^nX^\alpha)
 =q^{-k\alpha^2}Y^{n+k\alpha}X^\alpha.
 \label{eq:gj-k-twists}
\end{equation}
Hence on \(\alpha=m+1/2\),
\[
 \widetilde T_+^2(Y^nX^{m+1/2})
 =q^{-(2m+1)^2/2}Y^{n+2m+1}X^{m+1/2}.
\]
For the primitive solid-torus state
\[
 \Omega_\delta
 =\sum_{n\in\Z}Y^{n+\delta}(X^{1/2}-X^{-1/2}),
\]
this yields
\begin{equation}
 \widetilde T_+\Omega_\delta
   =q^{-1/4}\Omega_{\delta+1/2},
 \qquad
 \widetilde T_+^2\Omega_\delta
   =q^{-1/2}\Omega_\delta.
 \label{eq:primitive-two-twist}
\end{equation}

Equation (36) of \cite[version 1]{GuicardiJagadaleTQFT2025} uses exponent
\(-(2m+1)^2/4\) for the two-step support shift.  It is therefore smaller by
a factor of two than \eqref{eq:gj-k-twists}.  The later general modular
formulas use the proved one-step action, so we use
\eqref{eq:gj-k-twists}--\eqref{eq:primitive-two-twist} and do not use
equation (36) for the two-step phase.

The ratio between the two phases is \(q^{-\alpha^2}\), which depends on the
monomial.  It cannot be absorbed into a single mapping-class scalar or a
rank-one framing line.  The allowed changes of trivialization likewise
retain the discrepancy, for the following explicit reasons.

A simultaneous change of basis \(G\) conjugates the operators and carries
the state to \(G\Omega_\delta\).  Equation~\eqref{eq:primitive-two-twist}
then gives
\[
 (G\widetilde T_+^2G^{-1})(G\Omega_\delta)
   =q^{-1/2}G\Omega_\delta.
\]
Thus its closed-loop eigenvalue cannot become \(q^{-1/4}\).
A sectorwise scalar \(c_\delta\) contributes
\(c_{\delta+1/2}/c_\delta\) and
\(c_\delta/c_{\delta+1/2}\) on the two steps; their product is one.

More generally, suppose a diagonal rescaling
\(D(e_{n,m})=\chi(n,m)e_{n,m}\) preserves the primitive up to a fixed
line scalar, \(D\Omega_\delta=c_\delta\Omega_\delta\).
Equality of its displayed coefficients forces
\(\chi(n+\delta,1/2)=\chi(n+\delta,-1/2)=c_\delta\) for every
\(n\in\Z\).  The rescaling ratio on the two-step shift is consequently
\[
 \frac{\chi(n+\delta\mathbin\pm1,\mathbin\pm1/2)}
      {\chi(n+\delta,\mathbin\pm1/2)}=1.
\]
If the dagger pairing is retained, the corresponding opposite-cotest
rescaling is forced to be inverse, so it supplies no additional loop
factor.  These arguments cover the simultaneous changes of trivialization,
sector scalars, and primitive-preserving diagonal gauges with the stated
pairing and line compatibility.

Finally, multiplying \(\widetilde T_+\) by a new scalar \(u\) is not a
conjugation: it sends the algebra unit to \(u\) and fails to be a unital
algebra action unless \(u=1\).  Declaring such a scalar to be a new
projective multiplier changes the framing cocycle.  Within the specified
allowed changes, the printed two-step discrepancy therefore cannot be
removed while retaining the proved one-step action and primitive cap.

The comparison throughout this paper therefore uses the proved one-step
monomial action, its displayed iterates and the coefficient pairing on its
declared domain.  None of these separate-target calculations supplies the
common continuous embeddings excluded by Theorem~\ref{thm:formal-p6b}.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}